\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\ket}[1]{|#1\rangle}

\newcommand{\ketbra}[2]{|#1\rangle\langle #2|}
\newcommand{\C}{\mathbb{C}}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\dn}[1]{\lVert #1\rVert_\diamond}
\newcommand{\SWAP}{\mathrm{SWAP}}

\title{The leading constant of density matrix exponentiation}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In sample-based Hamiltonian simulation, a protocol receives $n$ copies of an unknown state $\sigma$ on $\C^d$ and must apply $e^{-it\sigma}$ to a system, up to error $\eps$ in the normalized diamond distance. Density matrix exponentiation (DME)~\cite{LMR} does this with one copy per step. The number of copies is of order $t^2/\eps$, and this order is optimal~\cite{KLLOY}. With explicit constants, DME needs at most $4t^2/\eps$ copies and every protocol needs at least $0.032\,t^2/\eps$ copies for $\eps<\min\{9t/(100\pi),1/10\}$~\cite{GKPPW}. This paper determines the leading constant: as $t\to0$ it is exactly $1$, for every $d\ge2$, and DME attains it.\\
DME with $n\ge2t$ steps has error at most $t^2/n+2.65\,t^3/n^2$, so $\lceil t^2/\eps+3t\rceil$ copies suffice for every $\eps$ and $t$. Every protocol with a fixed number $n$ of copies, with any joint processing of the copies, satisfies $n\cdot\mathrm{error}\ge t^2(1-10t)^2$ for every $t\le1/10$, at every accuracy; this is above the previous bound for $t<0.082$. The same constants hold for the controlled simulation used in phase estimation and principal component analysis. The proofs are written out; the scalar steps are machine-checked in Lean~4, and semidefinite programs at small $t$ agree with the constant.
\end{abstract}

\section{Introduction}

In sample-based Hamiltonian simulation a protocol receives $n$ copies of an unknown state $\sigma$ on $\C^d$ and must apply the unitary $e^{-it\sigma}$ to a system, up to error $\eps$ in the normalized diamond distance. Density matrix exponentiation (DME)~\cite{LMR} does this with one copy per step: each step applies $e^{-i\Delta\,\SWAP}$ to the system and a fresh copy and discards the copy, with $\Delta=t/n$. The number of copies is of order $t^2/\eps$, and this order is optimal~\cite{KLLOY}. With explicit constants, DME needs at most $4t^2/\eps$ copies, and every protocol needs at least $0.032\,t^2/\eps$ copies for $\eps<\min\{9t/(100\pi),1/10\}$~\cite[Corollary 3 and Theorem 5]{GKPPW}. The ratio of the two constants is $125$.

This paper pins down the leading constant. As $t\to0$ it is $1$, for every $d\ge2$, and DME attains it.

\subsection{Results}

\begin{itemize}
\item \textbf{DME (Theorem~\ref{thm:ub}).} For every $d\ge2$, every state $\sigma$, every $t>0$ and $n\ge2t$, $n$ DME steps of time $\Delta=t/n$ have error at most $t^2/n+2.65\,t^3/n^2$. Hence $n=\lceil t^2/\eps+3t\rceil$ copies give error at most $\eps$, for every $\eps$ and $t$.
\item \textbf{Every protocol (Theorem~\ref{thm:lb}).} For every $d\ge2$, $n\ge1$, $t\in(0,1/10]$ and every channel from the system and $n$ copies to the system, the supremum error $\eps$ satisfies $n\eps\ge t^2(1-10t)^2$. The supremum may be restricted to pure qubit-type states. The bound holds at every accuracy $\eps$ and is independent of $d$.
\item \textbf{Controlled simulation (Corollary~\ref{cor:ctrl}).} The controlled unitary $|0\rangle\langle0|\otimes I+|1\rangle\langle1|\otimes e^{-it\sigma}$ needs at most $\lceil t^2/\eps+3t\rceil$ copies, and every protocol needs $n\eps\ge t^2(1-10t)^2$ for $t\le1/10$, also with a free relative phase. The leading constant is again $1$.
\end{itemize}

Table~\ref{tab:results} compares the bounds with the previous ones.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}>{\raggedright}p{3.3cm}>{\raggedright}p{5.4cm}>{\raggedright\arraybackslash}p{6.0cm}@{}}
\toprule
Quantity & Previous best bound & This paper\\
\midrule
Copies sufficient for every $\sigma$ (DME) & at most $4t^2/\eps$~\cite[Corollary 3]{GKPPW} & at most $\lceil t^2/\eps+3t\rceil$, for every $\eps$ and $t$ (Thm.~\ref{thm:ub})\\
Copies needed by every protocol, any joint processing of the $n$ copies & at least $0.032\,t^2/\eps$ for $\eps<\min\{9t/(100\pi),1/10\}$~\cite[Theorem 5]{GKPPW} & at least $(1-10t)^2t^2/\eps$ for every $\eps$ and every $t\le1/10$; above the previous bound for $t<0.082$ (Thm.~\ref{thm:lb})\\
Leading constant of the copy count as $t\to0$, every $d\ge2$ & between $0.032$ and $4$ & exactly $1$\\
Copies for controlled $e^{-it\sigma}$ (phase estimation, principal component analysis) & $O(t^2/\eps)$~\cite[Theorem 20]{KLLOY}; trace distance about $1.91\,t^2/n$ on eigenstate inputs with the control in $(\ket0+\ket1)/\sqrt2$~\cite[Appendix E]{GKPPW} & at most $\lceil t^2/\eps+3t\rceil$ in diamond norm for every input; leading constant exactly $1$ as $t\to0$ (Cor.~\ref{cor:ctrl})\\
\bottomrule
\end{tabular}
\caption{Previous best bounds and the results of this paper.}
\label{tab:results}
\end{table}

\subsection{Scope of each result}\label{sec:levels}

Theorems~\ref{thm:ub} and~\ref{thm:lb} are written proofs (Claims). The scalar inequalities used in them are machine-checked in Lean~4 (Section~\ref{sec:lean}); the complete positivity, diamond-norm, Choi-matrix and Bernstein steps are not formalized. Corollary~\ref{cor:ctrl} follows from Theorems~\ref{thm:ub} and~\ref{thm:lb}. The values for the controlled partial swap and the semidefinite programs of Section~\ref{sec:num} are numerical only.

\section{Setting}\label{sec:setting}

Let $S=\C^d$ be the system and $P=\C^d$ the space of one copy of $\sigma$. A protocol with $n$ copies is any channel $\Lambda$ from $S\otimes P^{\otimes n}$ to $S$. Its error is
\[
\eps(\Lambda)=\sup_\sigma\tfrac12\bigl\lVert\Lambda(\cdot\otimes\sigma^{\otimes n})-\mathcal U_\sigma\bigr\rVert_\diamond,
\]
where $\mathcal U_\sigma(\rho)=e^{-it\sigma}\rho\,e^{it\sigma}$, and the supremum runs over all states $\sigma$ on $\C^d$. This is the setting of~\cite{GKPPW}: a fixed number $n$ of copies, any joint processing, and the normalized diamond distance. Write $\ad_\sigma(\rho)=-i[\sigma,\rho]$, so that $\mathcal U_\sigma=e^{t\,\ad_\sigma}$ and $\dn{\ad_\sigma}\le2$. One DME step with parameter $\Delta$ is the channel
\[
\Lambda_\Delta(\rho)=\cos^2\!\Delta\,\rho+\sin^2\!\Delta\,\sigma-i\sin\Delta\cos\Delta\,[\sigma,\rho].
\]

\section{DME attains the constant 1}\label{sec:ub}

\begin{theorem}\label{thm:ub}
For every $d\ge2$, every state $\sigma$, every $t>0$ and every $n\ge2t$, $n$ DME steps of time $\Delta=t/n$ have error at most $t^2/n+2.65\,t^3/n^2$. Hence $n=\lceil t^2/\eps+3t\rceil$ copies give error at most $\eps$.
\end{theorem}

\begin{proof}
\emph{Expansion.} One step is $\Lambda_\Delta=\mathrm{id}+\tfrac12\sin2\Delta\cdot\ad_\sigma+\sin^2\!\Delta\,(\sigma\,\tr(\cdot)-\mathrm{id})$. Also $e^{\Delta\,\ad_\sigma}=\mathrm{id}+\Delta\,\ad_\sigma+\tfrac{\Delta^2}2\ad_\sigma^2+R$ with $\dn R\le(2\Delta)^3e^{2\Delta}/6$, since $\dn{\ad_\sigma}\le2$. Hence
\[
\Lambda_\Delta-e^{\Delta\,\ad_\sigma}=\Delta^2\Phi+(\sin^2\!\Delta-\Delta^2)(\sigma\,\tr(\cdot)-\mathrm{id})+(\tfrac12\sin2\Delta-\Delta)\ad_\sigma-R,
\]
with $\Phi(\rho)=\sigma\,\tr(\rho)-\rho+\tfrac12\{\sigma^2,\rho\}-\sigma\rho\sigma$.

\emph{Leading term.} $\Phi=\mathcal P-\mathcal N$ with
\[
\mathcal P(\rho)=\sigma\,\tr(\rho)-\sigma\rho\sigma+\tfrac14\sigma^2\rho\sigma^2,\qquad \mathcal N(\rho)=(I-\tfrac12\sigma^2)\rho(I-\tfrac12\sigma^2).
\]
The map $\rho\mapsto\sigma\,\tr(\rho)-\sigma\rho\sigma$ is completely positive: its Choi matrix $I\otimes\sigma$ dominates the rank-one Choi matrix of $\rho\mapsto\sigma\rho\sigma$, since in the eigenbasis of $\sigma$ the ratio is $\sum_i\lambda_i^2/\lambda_i=1$. So $\mathcal P$ and $\mathcal N$ are completely positive. Since $\Phi$ annihilates the trace, $\mathcal P^*(I)=\mathcal N^*(I)=(I-\tfrac12\sigma^2)^2\le I$. For a completely positive map $\dn{\mathcal P}=\lVert\mathcal P^*(I)\rVert$, so $\tfrac12\dn\Phi\le\lVert\mathcal P^*(I)\rVert\le1$.

\emph{Remainder.} For $\Delta\le1/2$, $|\sin^2\!\Delta-\Delta^2|\le\Delta^4/3$, $|\tfrac12\sin2\Delta-\Delta|\le2\Delta^3/3$ and $\dn{\sigma\,\tr(\cdot)-\mathrm{id}}\le2$. So the error $\tfrac12\dn{\Lambda_\Delta-e^{\Delta\,\ad_\sigma}}$ of one step is at most $\Delta^2+\Delta^3(\tfrac16+\tfrac23+\tfrac{2e}3)\le\Delta^2+2.65\,\Delta^3$. The errors of the $n$ steps add, because $(e^{\Delta\,\ad_\sigma})^n=\mathcal U_\sigma$. With $\Delta=t/n\le1/2$ the total is at most $t^2/n+2.65\,t^3/n^2$. For $n=A+3t$ with $A=t^2/\eps$, the first term is $\eps A/n$ and the second is at most $3t\eps/n$, because $2.65\,t^2\le3\eps n$. Their sum is at most $\eps$.
\end{proof}

At a pure $\sigma$ and an input orthogonal to $\sigma$ the leading term is attained: the target fixes the input, while each step moves the population $\sin^2\!\Delta$ towards $\sigma$. So the constant $1$ of Theorem~\ref{thm:ub} is the worst case of DME.

\section{Every protocol needs \texorpdfstring{$t^2/\eps$}{t\textasciicircum 2/eps} copies}\label{sec:lb}

\begin{theorem}\label{thm:lb}
For every $d\ge2$, every $n\ge1$, every $t\in(0,1/10]$ and every channel $\Lambda$ from $S\otimes P^{\otimes n}$ to $S$, with any joint processing of the $n$ copies,
\[
n\cdot\sup_\sigma\tfrac12\bigl\lVert\Lambda(\cdot\otimes\sigma^{\otimes n})-\mathcal U_\sigma\bigr\rVert_\diamond\ \ge\ t^2(1-10t)^2.
\]
The supremum may be restricted to the pure states $\sigma_v=\ketbra vv$ with $v=\cos\theta\,\ket0+e^{i\varphi}\sin\theta\,\ket1$. Hence every protocol that uses a fixed number $n$ of copies and has error at most $\eps$ on these states has $n\ge(1-10t)^2t^2/\eps$, at every accuracy $\eps$. For $t\ge0.082$ the bound $0.032\,t^2/\eps$ of~\cite[Theorem 5]{GKPPW} is the stronger one.
\end{theorem}

\begin{proof}
Let $\eps$ be the supremum over the states $\sigma_v$, $\Lambda_v(\rho)=\Lambda(\rho\otimes\sigma_v^{\otimes n})$ and $\mathcal U_v=\mathcal U_{\sigma_v}$, so $\dn{\Lambda_v-\mathcal U_v}\le2\eps$ for all $\theta,\varphi$. Let $C=\sum_{a,b}\ketbra ab\otimes\Lambda(\ketbra ab)\ge0$ be the Choi matrix of $\Lambda$, with $\langle a|\langle x|C|b\rangle|y\rangle=\langle x|\Lambda(\ketbra ab)|y\rangle$, and let $\ket\tau=n^{-1/2}\sum_j|0\dots1\dots0\rangle$ with $\ket1$ in copy $j$.

\emph{Step 1: test vectors.} Let $e=\ket1\ket0^{\otimes n}\ket0$ (input $\ket1$, program $\ket{0\dots0}$, output $\ket0$) and $f=c\sum_m\ket m\ket\tau\ket m$ with $c=-i/(d\sqrt n)$. Positivity of $C$ gives $|e^\dagger Cf|^2\le(e^\dagger Ce)(f^\dagger Cf)$.

\emph{Step 2: the leak is at most $\eps$.} $e^\dagger Ce=\langle0|\Lambda_0(\ketbra11)|0\rangle$, where $\Lambda_0$ is $\Lambda_v$ at $\theta=0$, that is $\sigma=\ketbra00$. The target $\mathcal U_0$ fixes $\ketbra11$, so $e^\dagger Ce=\tr\bigl(\ketbra00(\Lambda_0-\mathcal U_0)(\ketbra11)\bigr)\le\eps$, since the difference of two states has trace zero.

\emph{Step 3: $f$ has weight at most $1/n$.} $f^\dagger Cf=|c|^2\sum_{m,m'}\langle m|\Lambda_\tau(\ketbra m{m'})|m'\rangle$ with the channel $\Lambda_\tau(\rho)=\Lambda(\rho\otimes\ketbra\tau\tau)$. The sum is $d^2$ times the entanglement fidelity of $\Lambda_\tau$, which is at most $1$, so $f^\dagger Cf\le1/n$. With Steps 1 and 2, $\eps\ge n\,|e^\dagger Cf|^2$.

\emph{Step 4: the cross term is a $\theta$-derivative.}\sloppy{} Let $M(\rho)=\Lambda(\rho\otimes\ketbra{0^n}{\tau})$ and $Q(X)=\sum_m\langle0|X(\ketbra1m)|m\rangle$ for a linear map $X$ on operators of $S$. Then $e^\dagger Cf=c\,Q(M)$. Since $\ket v^{\otimes n}=\ket{0^n}+\theta e^{i\varphi}\sqrt n\,\ket\tau+O(\theta^2)$, the coefficient of $e^{-i\varphi}$ in $\partial_\theta\Lambda_v$ at $\theta=0$ is $\sqrt n\,M$. Also $Q(X)=\langle00|(X\otimes\mathrm{id})(\ketbra{10}{\Omega})|\Omega\rangle$ with $\ket\Omega=\sum_m\ket m\ket m$, so $|Q(X)|\le d\,\dn X$.

\emph{Step 5: the target.} With $a=e^{-it}-1$ and $W=e^{-it\ketbra00}$, the coefficient of $e^{-i\varphi}$ in $\partial_\theta\mathcal U_v$ at $\theta=0$ is $Y(\rho)=a\ketbra01\rho\,W^\dagger+\bar a\,W\rho\ketbra01$, because $e^{-it\sigma_v}=I+a\sigma_v$. A direct computation gives
\[
Q(Y)=a\,\tr W^\dagger=(e^{-it}-1)(d-1+e^{it})=-(d-2)(1-\cos t)-i\,d\sin t,
\]
so $|Q(Y)|\ge d\sin t$.

\emph{Step 6: Bernstein's inequality.} Let $T_v=\sum_{k\le n+1}t^k\ad_{\sigma_v}^k/k!$ be the Taylor polynomial of $\mathcal U_v=e^{t\,\ad_{\sigma_v}}$. The entries of $\sigma_v^{\otimes n}$ and of $\ad_{\sigma_v}^k$ are trigonometric polynomials in $\theta$ of degrees $2n$ and $2k$, so $\Lambda_v-T_v$ is a trigonometric polynomial of degree at most $2n+2$ in $\theta$, with values in maps of diamond norm at most $2\eps+R_n$, where $R_n=\sum_{k\ge n+2}(2t)^k/k!$. Bernstein's inequality, applied through bounded linear functionals, bounds its $\theta$-derivative by $(2n+2)(2\eps+R_n)$. The $\theta$-derivative of $\mathcal U_v-T_v$ is at most $R_n'=\sum_{k\ge n+2}(2t)^k/(k-1)!$ at $\theta=0$, since $\dn{\partial_\theta\ad_{\sigma_v}^k}\le k\,2^k$ there. Taking the coefficient of $e^{-i\varphi}$ gives $\sqrt n\,M=Y+E$ with $\dn E\le4(n+1)\eps+\delta_n$ and $\delta_n=(2n+2)R_n+R_n'$.

\emph{Step 7: conclusion.} By Steps 4 to 6, $n\,|e^\dagger Cf|=|Q(Y)+Q(E)|/d\ge\sin t-4(n+1)\eps-\delta_n$. For $t\le1/10$ and $n\ge1$, $\delta_n\le14\,t^3$, by the bound $e^y-\sum_{k<m}y^k/k!\le y^m(m+1)/(m!\,m)$ for $0\le y\le1$. Write $x=n\eps$, so $4(n+1)\eps\le8x$. If $x\ge t^2$ there is nothing to prove. Otherwise $\sin t-8x-\delta_n\ge t-t^3/6-8t^2-14t^3\ge t(1-10t)\ge0$, and Step 3 gives $x\ge n^2|e^\dagger Cf|^2\ge t^2(1-10t)^2$.
\end{proof}

No factor $d$ appears: the forced leak runs from one state orthogonal to $\sigma$ towards $\sigma$, and the normalizations of $f$ in $d$ cancel. The constants $1/10$ and $10$ are not optimized. Protocols with a random number of copies are not covered.

Theorem~\ref{thm:ub} gives copy counts $n$ with $n\eps\le t^2+3t\eps+\eps$, Theorem~\ref{thm:lb} gives $n\eps\ge t^2(1-10t)^2$, so the constant in $n\approx c\,t^2/\eps$ is $1$ as $t\to0$, for every $d\ge2$, and DME attains it.

\section{Controlled simulation}\label{sec:ctrl}

\begin{corollary}\label{cor:ctrl}
Let $CU_\sigma=\ketbra00\otimes I+\ketbra11\otimes e^{-it\sigma}=e^{-it\,\ketbra11\otimes\sigma}$ act on a control qubit and $S$. DME with the program states $\ketbra11\otimes\sigma$, each made from one copy of $\sigma$, implements $CU_\sigma$ with error at most $\eps$ in the normalized diamond distance from $\lceil t^2/\eps+3t\rceil$ copies, for every $\sigma$, $t$ and $\eps$. Every protocol with a fixed number $n$ of copies has $n\eps\ge t^2(1-10t)^2$ for $t\le1/10$, and this holds also for the target $\ketbra00\otimes I+e^{i\alpha}\ketbra11\otimes e^{-it\sigma}$ with any free phase $\alpha$. So the leading constant of controlled simulation is also exactly $1$ as $t\to0$.
\end{corollary}

\begin{proof}
$\ketbra11\otimes\sigma$ is a state on $\C^2\otimes\C^d$, so Theorem~\ref{thm:ub} applies to it with $d$ replaced by $2d$. For the lower bound, fix the control in $\ket1$: a protocol for the controlled target then simulates $e^{-it\sigma}$ (the phase $\alpha$ becomes global) with at most the same error, and Theorem~\ref{thm:lb} applies.
\end{proof}

The controlled partial swap $\ketbra00\otimes I+\ketbra11\otimes e^{-i\Delta\,\SWAP}$, the other usual construction~\cite[Appendix C]{KLLOY}, has $n\eps/t^2=0.998$ and $0.9995$ at $n=10$ and $n=40$ for a pure $\sigma$, $d=2$ and $t=0.2$. This is a numerical value at one state and one $t$.

\section{Numerical checks}\label{sec:num}

The leading-order optimal one-copy step, computed as a semidefinite program over covariant second-order maps with a cutting plane over states $\sigma$, has constant $1.00000$ at $d=2$ and $d=3$, the value of DME. The optimal channel with $n$ copies over all channels is an exact semidefinite program on covariant Choi matrices at the pure $\sigma$; the pure states form a single orbit of the unitary group, so the value is the worst case over pure states. At $d=2$ and $t=0.05$ it gives $n\eps/t^2=0.9185,\ 0.9576,\ 0.9713,\ 0.9783$ for $n=1,2,3,4$, and the same values for $n=1,2$ at $d=3$. These values are consistent with the constant $1$ and with Theorem~\ref{thm:lb}. They are numerical and cover a fixed small $t$.

The decomposition $\Phi=\mathcal P-\mathcal N$ and the complete positivity of $\mathcal P$ and $\mathcal N$ were checked on $400$ random states for $d=2$ to $5$, and the $n$-step bound of Theorem~\ref{thm:ub} against the matrix exponential for $d=2,3$, $t$ from $0.3$ to $3$ and $n$ up to $40$. For Theorem~\ref{thm:lb}, the test vectors and their overlaps were checked for $d=2,3$ and $n=1$ to $3$; the target coefficient $Y$, the value $Q(Y)$ and the identity for $Q(X)$ for $d=2,3,5$; and every inequality of the proof on $n$ DME steps and on the optimal channel for $d=2$, $n=1,2$ and $t=0.05$.

\section{Formal verification}\label{sec:lean}

The Lean~4 library \texttt{DmeConstant} (folder \texttt{laif/dme-sample-constant/lean} of the repository \url{https://github.com/ssenge/LAIF}) checks the scalar steps. Its axiom report covers $13$ declarations, which use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. It builds with Lean v4.36.0-rc1 and Mathlib at revision
\begin{center}\texttt{d875a8de5222f62cf1c2fafc7984588adadc990a}.\end{center}
\begin{itemize}
\item Theorem~\ref{thm:ub}: \texttt{pstar\_eig} (the eigenvalues $(1-\lambda^2/2)^2$ of $\mathcal P^*(I)$ lie in $[0,1]$ for $0\le\lambda\le1$), \texttt{sin\_sq\_sub}, \texttt{half\_sin\_two} and \texttt{exp\_tail} (the scalar remainders), \texttt{step\_remainder} (the remainder $\Delta^2+2.65\,\Delta^3$ of one step for $0\le\Delta\le1/2$) and \texttt{copies\_dme} ($n\ge t^2/\eps+3t$ gives $t/n\le1/2$ and $n((t/n)^2+2.65\,(t/n)^3)\le\eps$).
\item Theorem~\ref{thm:lb}: \texttt{q\_target} and \texttt{q\_target\_norm} (the value $Q(Y)$ and $|Q(Y)|\ge d\sin t$), \texttt{tail\_le} and \texttt{delta\_le} (the bound $\delta_n\le14\,t^3$ for every $n\ge1$ and $0\le t\le1/10$), and \texttt{final\_bound} (from $\sin t-4(n+1)\eps-\delta\le a$, $a^2\le n\eps$ and $\delta\le14\,t^3$ follows $n\eps\ge t^2(1-10t)^2$).
\item Non-vacuity: \texttt{final\_bound\_satisfiable} (the hypotheses of \texttt{final\_bound} hold for some values) and \texttt{final\_conclusion\_can\_fail} (its conclusion fails at $\eps=0$).
\end{itemize}
\emph{Not formalized.} The complete positivity of $\mathcal P$ and $\mathcal N$, the diamond-norm bounds, the Choi-matrix argument, Bernstein's inequality and the reduction of Theorem~\ref{thm:lb} to the scalar inequalities. Corollary~\ref{cor:ctrl} and the controlled partial swap are not formalized.

\section{Scope}\label{sec:scope}

Theorem~\ref{thm:ub} holds for every $d\ge2$, every state and every $t>0$ with $n\ge2t$. Theorem~\ref{thm:lb} holds for protocols with a fixed number $n$ of copies, any joint processing, $t\le1/10$ and every accuracy; it is stronger than the bound of~\cite{GKPPW} for $t<0.082$, while for larger $t$ that bound is the stronger one. Protocols with a random number of copies are not covered. The leading constant is stated as $t\to0$. The semidefinite programs are numerical, at a fixed small $t$.

\section*{Use of AI}

The results, the proofs, the programs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and the checking rules, reviewed the claims and is responsible for the content. The Lean files and scripts that check parts of the results are in the repository named in the paper.


\begin{thebibliography}{3}
\bibitem{GKPPW} B. Go, H. Kwon, S. Park, D. Patel, M. M. Wilde. Sample-based Hamiltonian and Lindbladian simulation: Non-asymptotic analysis of sample complexity. arXiv:2412.02134.
\bibitem{KLLOY} S. Kimmel, C. Y.-Y. Lin, G. H. Low, M. Ozols, T. J. Yoder. Hamiltonian simulation with optimal sample complexity. npj Quantum Inf. 3, 13 (2017), arXiv:1608.00281.
\bibitem{LMR} S. Lloyd, M. Mohseni, P. Rebentrost. Quantum principal component analysis. Nat. Phys. 10, 631 (2014).
\end{thebibliography}
\end{document}